\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Two-list disjointness and multiset equality need superlinear circuits},pdfauthor={Yan Ru Pei},pdfkeywords={circuit lower bounds, set disjointness, multiset equality, element distinctness, tensor networks, counting circuits, unambiguous circuits}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\newtheorem{inp}[lemma]{Input}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}

\newcommand{\DISJ}{\mathrm{DISJ}}
\newcommand{\MSE}{\mathrm{MSE}}
\newcommand{\ED}{\mathrm{ED}}
\newcommand{\Inc}{\mathrm{Inc}}
\newcommand{\Cov}{\mathrm{Cov}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\set}{\operatorname{set}}

\title{Two-list disjointness and multiset equality need superlinear circuits}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{December 3, 2026. DOI: \href{https://doi.org/10.5281/zenodo.24815236}{10.5281/zenodo.24815236}} % DOI-LINE

\begin{document}
\maketitle

\begin{abstract}
Two-list disjointness asks whether two lists of $N$ words of $b$ bits share a word. Multiset equality asks whether the second list is a rearrangement of the first. Both inputs have $n=2Nb$ bits. Theorem~2.2 of the OpenAI Math Release manuscript \emph{The matrix multiplication exponent is nine fourths} bounds the volume of tensor networks that test list distinctness. From it we derive a gate lower bound for both problems. Fix $C\ge2$ and let $N$ be large. Whenever $\tfrac32\log_2N+2\le b\le C\log_2N$, every fan-in-two Boolean circuit for either problem has at least $c\,n(\log n)^{\sigma}$ gates, where $c>0$ depends only on $C$. Here $\sigma>0$ is the constant of that theorem over any fixed finite field. This regime contains $b=2\lceil\log_2N\rceil+O(1)$. The same bound holds for unambiguous circuits, and for circuits that count witnesses modulo a prime $p$ with $\sigma$ taken over a field of characteristic $p$. This answers a question of Cruz, who asked for such a bound for a single instance of two-list disjointness. The proof uses a unique sorting certificate. It writes list distinctness as a contraction of one multiset-equality instance, or of one disjointness instance with signed selector bits, against a comparator chain of linear size. The cited theorem is used as stated; we have not checked its proof.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

A \emph{list} of $N$ words of $b$ bits is $A=(a_1,\dots,a_N)\in(\{0,1\}^b)^N$. As an input it is the $Nb$ bits of $a_1,\dots,a_N$ in order, and $\set(A)=\{a_1,\dots,a_N\}$. For two lists $A,B$ of $N$ words of $b$ bits, on $n=2Nb$ input bits, define
\begin{align*}
\DISJ_{N,b}(A,B)&=1\iff a_i\ne b_j\ \text{for all } i,j,\\
\MSE_{N,b}(A,B)&=1\iff \text{there is a permutation $\pi$ of $\{1,\dots,N\}$ with } b_j=a_{\pi(j)}\ \text{for all } j.
\end{align*}
So $\DISJ$ asks whether $\set(A)\cap\set(B)=\emptyset$, and $\MSE$ whether $B$ is a rearrangement of $A$, that is, whether every word occurs equally often in both lists. Repeated words within one list are allowed in both problems. \emph{Element distinctness} $\ED_{N,b}(A)=1$ holds when $a_1,\dots,a_N$ are pairwise distinct. Sorting decides all three problems. The sorting network of Ajtai, Koml\'os and Szemer\'edi \cite{aks83} has $O(N\log N)$ comparators. Each compare-exchange of $b$-bit words costs $O(b)$ gates, so this gives circuits of size $O(Nb\log N)$, which is $O(n\log n)$ when $b=\Theta(\log N)$.

Theorem~2.2 of the OpenAI Math Release manuscript \cite{oai379g} (Input~\ref{inp:volume} below) lower-bounds the volume of every tensor network that tests whether many lists of $2^w$ words of $2w$ bits are each distinct. Cruz \cite{cruz06}, Weis \cite{weis} and Robin \cite{robin} observed that the circuit-to-network simulation in \cite[proof of Proposition~2.3]{oai379g} turns this into an $\Omega(n(\log n)^\sigma)$ gate lower bound for element distinctness. In \cite[\S10]{cruz06} Cruz splits the indices into their $w$ coordinates, which gives $w$ calls to two-list disjointness and loses a factor $\Theta(\log n)$. Among the open problems listed there, he asks whether the same bound holds ``for a single instance of two-list disjointness, at linear bit cost''. We prove that it does, and that the same holds for multiset equality.

Circuits have gates of fan-in at most two, each computing an arbitrary Boolean function of its inputs, with unrestricted fan-out and depth. Size counts gates. Circuits that \emph{count modulo $p$} and \emph{unambiguous} circuits are defined in Definition~\ref{def:circuits}. A deterministic circuit is unambiguous, and an unambiguous circuit counts modulo every prime.

\begin{theorem}\label{thm:main}
Let $k$ be a finite field of characteristic $p$, and let $\sigma=\sigma(k)>0$ be the constant of Input~\ref{inp:volume} over $k$, which is \cite[Theorem~2.2]{oai379g} used as stated; lowering $\sigma$ if necessary, assume $\sigma\le1$. There are $N_0=N_0(k)$ and an absolute constant $c_0>0$ with the following property. Let $N\ge N_0$ and let $b$ be an integer with $b\ge\tfrac32\log_2N+2$. Then:
\begin{itemize}
\item[(a)] every circuit computing $\DISJ_{N,b}$ or $\MSE_{N,b}$ by counting modulo $p$ has at least $c_0N(\log_2N)^{1+\sigma}$ gates;
\item[(b)] for every $C\ge2$ there is $N_1=N_1(k,C)$ such that, if also $N\ge N_1$ and $b\le C\log_2N$, this number of gates is at least $(c_0/4C)\,n(\log_2n)^{\sigma}$, where $n=2Nb$.
\end{itemize}
In particular, for every finite field $k$, (a) and (b) hold with $\sigma=\sigma(k)$ for every fan-in-two Boolean circuit and every unambiguous circuit. They also cover $b=2\lceil\log_2N\rceil+d$ for every fixed integer $d$, with $C=3$, for all large $N$.
\end{theorem}

The proof gives $c_0=1/1536$. The bound transfers the bound for element distinctness with no loss in the exponent $\sigma$. Where it applies, it is the first superlinear bound for $\DISJ$ or $\MSE$ against general circuits of which we are aware. Like the bound for element distinctness, it is superlinear only by the factor $(\log n)^\sigma$, against the $O(n\log n)$ upper bound above. The only nonelementary input is \cite[Theorem~2.2]{oai379g}.

\paragraph{Method.} The proof writes distinctness as a sum over a sorted certificate:
\begin{equation}\label{eq:intro}
\ED(A)=\sum_{Y}\Inc(Y)\,\MSE(A,Y)=\sum_{Y,\,s}\Inc(Y)\prod_v\varepsilon(s_v)\,\DISJ\bigl((a_i,0)_i,\,(y_v,s_v)_v\bigr).
\end{equation}
Here $Y$ ranges over all lists, $\Inc(Y)$ tests whether $Y$ is strictly increasing, $s\in\{0,1\}^N$ is a vector of selector bits, and $\varepsilon(1)=1$, $\varepsilon(0)=-1$. Both identities hold over $\Z$ (Lemmas~\ref{lem:cert} and~\ref{lem:reserve}). In a tensor network a sum over $Y$ and $s$ costs only the wires that carry them. So a network for $\MSE$ or $\DISJ$, joined to a comparator chain of linear size, gives a network for $\ED$ (Proposition~\ref{prop:reduction}). The bound for lists of $2^w$ words of $2w$ bits then transfers. Word lengths between $\tfrac32\log_2N$ and $2\log_2N$ come from the many-list form of Input~\ref{inp:volume} (Lemma~\ref{lem:batch}).

\paragraph{Credits.} The question is Cruz's \cite[\S10]{cruz06}. The lower bound is a corollary of \cite[Theorem~2.2]{oai379g}, and all credit for that theorem belongs to its authors. Each step comes from a source, as follows.
\begin{itemize}
\item The sorting certificate in the first identity of \eqref{eq:intro} is from Cruz \cite[\S4, Lemma~4.1]{cruz10} and Weis \cite[\S6.4]{weis}. Cruz checks rearrangement by three table lookups. Here a single $\MSE$ instance checks it.
\item The signed selector bits that choose between a reserve word and a comparison word are the device of \cite[\S4.1]{oai379g}. That section uses them inside the second of two distinctness tests. Schlesinger's pull request \cite{cslib8578} uses them inside one.
\item The circuit-to-network simulation is from \cite[proof of Proposition~2.3]{oai379g}. Witness bits are summed as in \cite[Lemma~2.2]{cruz10} and \cite[Corollary~4.4]{weis}.
\item The definitions of counting circuits follow \cite[Definition~4.3]{weis}.
\end{itemize}
What is new is the observation that $\MSE$ alone, and a single $\DISJ$ instance with selector bits, verify the sorting certificate, together with the batch encoding of Lemma~\ref{lem:batch}.

\section{Networks, circuits and the imported bound}\label{sec:prelim}

\begin{definition}[Networks; {\cite[\S2.1, p.~7]{oai379g}}]\label{def:networks}
Fix a field $k$.
\begin{itemize}
\item A \emph{bit tensor} of arity $u$ is a function $\{0,1\}^u\to k$. A \emph{network} over $k$ is a finite set of vertices, each carrying a bit tensor (its \emph{table}), together with a set of \emph{wires}.
\item A wire pairs two argument positions, and each position lies in at most one wire. Each unpaired position is a named \emph{exterior bit}, and distinct exterior bits have distinct names.
\item For a setting of the exterior bits, the network's value is the sum, over all settings of the internal wires, of the product of the vertex entries. This is the tensor the network \emph{represents}.
\item The network is \emph{trivalent} if every table has arity at most three. Its \emph{volume} counts the vertices and all wires, with each exterior bit counted as one wire.
\item For $f\colon\{0,1\}^m\to\{0,1\}$, $\vol_k(f)$ is the least volume of a trivalent network over $k$ whose exterior bits are the $m$ arguments of $f$ and which represents $f$, with the values $0$ and $1$ read in $k$.
\end{itemize}
\end{definition}

The wires are disjoint sets of positions, so a trivalent network with $V$ vertices has volume at most $V+3V=4V$. The definition in \cite{oai379g} does not restrict which positions a wire may pair. The networks we construct never pair two positions of one vertex, apart from those inside a given network $N_D$ in Proposition~\ref{prop:reduction}.

For $w\ge1$ let $D_w=\ED_{2^w,2w}$, a function of $n_w=2w\,2^w$ bits. For $t\ge1$, $D_w^{\otimes t}$ is the function of $t$ separate lists $x^{(1)},\dots,x^{(t)}$, each of $2^w$ words of $2w$ bits, with value $\prod_{\ell=1}^tD_w(x^{(\ell)})$. It has $tn_w$ exterior bits.

\begin{inp}[{\cite[Theorem~2.2, p.~7]{oai379g}}]\label{inp:volume}
For every finite field $k$ there is a constant $\sigma=\sigma(k)>0$ such that, for all sufficiently large $w$ and every integer $1\le t\le 2^w$,
\[
\vol_k\bigl(D_w^{\otimes t}\bigr)>t\,n_w\,w^{\sigma}.
\]
\end{inp}

This is \cite[Theorem~2.2]{oai379g} in our notation. That paper's $D_w$ is ``the zero-one tensor for a list of $2^w$ words of $2w$ bits each'', and its network for $D_w^{\otimes t}$ ``may connect vertices across lists''. Lowering $\sigma$ weakens the inequality when $w\ge1$, so we assume $\sigma\le1$. The proof in \cite[\S4]{oai379g} splits on whether $k$ has \emph{ports} \cite[\S4.2]{oai379g}. Without ports it gives every $\sigma<1/2$; with ports it gives some $\sigma<1/4$ that depends on constants imported from companion papers \cite[p.~14]{oai379g}. Which case holds for $\F_2$ is not settled in \cite{oai379g} (see also \cite[\S10]{cruz06}), so $\sigma(\F_2)$ is not explicit. This matters only for circuits that count modulo $2$: Boolean and unambiguous circuits may use any finite field (Theorem~\ref{thm:main}). We use Input~\ref{inp:volume} as stated and have not checked its proof. As of December~3, 2026 we found no posted erratum or audit report concerning it.

\begin{definition}[Circuits]\label{def:circuits}
A \emph{circuit} is a directed acyclic graph.
\begin{itemize}
\item Its sources are input bits, split into \emph{data bits} $z\in\{0,1\}^m$ and \emph{witness bits} $u\in\{0,1\}^g$. Every other node is a \emph{gate} of fan-in $0$, $1$ or $2$ computing an arbitrary Boolean function of its inputs. One node is the output, and the \emph{size} is the number of gates.
\item Write $\#C(z)=|\{u:C(z,u)=1\}|$, and let $p$ be a prime. The circuit $C$ computes $f\colon\{0,1\}^m\to\{0,1\}$
  \begin{itemize}
  \item \emph{by counting modulo $p$} if $\#C(z)\equiv f(z)\pmod p$ for all $z$;
  \item \emph{unambiguously} if $\#C(z)=f(z)$ for all $z$;
  \item \emph{deterministically} if $g=0$ and $C(z)=f(z)$ for all $z$.
  \end{itemize}
\end{itemize}
\end{definition}

These are the counting and unambiguous circuits of \cite[Definition~4.3]{weis}. Deterministic computation is unambiguous, and unambiguous computation is counting modulo every $p$.

\begin{lemma}[Gluing and closing]\label{lem:ops}
Let $N_1$ and $N_2$ be networks over $k$ with disjoint vertex sets and disjoint sets of exterior names. Both operations below keep a network trivalent and create no wire within a vertex.
\begin{itemize}
\item[(a)] Suppose $N_1$ represents $T_1(z,y)$ and $N_2$ represents $T_2(y',x)$, where $y$ and $y'$ have the same length $r$. Pairing the exterior bit $y_j$ of $N_1$ with $y'_j$ of $N_2$ for every $j$ gives a network representing $\sum_{y}T_1(z,y)T_2(y,x)$, of volume $\vol(N_1)+\vol(N_2)-r$.
\item[(b)] Suppose $N$ represents $T(z,x)$ with $z$ a single exterior bit. Attaching a new vertex with a unary table $\phi$ at $z$ gives a network representing $\sum_{z\in\{0,1\}}\phi(z)T(z,x)$, of volume $\vol(N)+1$.
\end{itemize}
\end{lemma}

\begin{proof}
The new wires are internal, and the sum over their settings can be taken after the sums inside $N_1$, $N_2$ and $N$. In (a) each pair of exterior wires becomes one internal wire. In (b) one vertex is added and the exterior wire of $z$ becomes internal.
\end{proof}

The next lemma is the simulation of \cite[proof of Proposition~2.3, p.~8]{oai379g}: ``use the zero-one table of each gate, copy bits at fan-outs with equality tables, and pin the output to one''. We add the witness bits and count the volume.

\begin{lemma}[Circuits to networks]\label{lem:sim}
Let $C$ be a circuit of size $s$ with data bits $z\in\{0,1\}^m$, and let $k$ be any field. There is a trivalent network over $k$ with exterior bits $z$ that represents $z\mapsto\#C(z)\cdot1_k$ and has volume at most $24s+4m+12$. Hence $\vol_k(f)\le24s+4m+12$ in two cases:
\begin{itemize}
\item $C$ computes $f$ by counting modulo $\operatorname{char}k=p$;
\item $C$ computes $f$ unambiguously, in particular deterministically, and $k$ is any field.
\end{itemize}
\end{lemma}

\begin{proof}
Call a witness bit \emph{used} if a gate reads it or it is the output. Let $r$ be the number of unused witness bits and $C'$ the circuit with them deleted. Then $\#C(z)=2^r\#C'(z)$. Gates read at most $2s$ nodes in all, so $C'$ has at most $2s+1$ witness bits.

\emph{Construction.} For each node $v$ of $C'$ let $D_v$ be its number of \emph{uses}: the gate argument positions that read $v$, counted with multiplicity, plus one if $v$ is the output. The vertices and wires are as follows.
\begin{itemize}
\item \emph{Gates.} For each gate $g$ of fan-in $j\le2$, one vertex of arity $j+1$ with table $\ind{c=g(a_1,\dots,a_j)}$, where the last position $c$ is its \emph{output position}.
\item \emph{Pin.} One unary vertex with table $2^r\ind{c=1}$, whose position counts as one use of the output node.
\item \emph{Copies.} For each node $v$ we join its uses (and, if $v$ is a gate, its output position) as follows.
  \begin{itemize}
  \item If $D_v\ge2$, take a path of $D_v-1$ ternary equality vertices, with table $\ind{a=b=c}$. It has $D_v+1$ free positions. Wire $D_v$ of them to the uses of $v$. If $v$ is a gate, wire the last one to its output position; if $v$ is an input, leave it unpaired and name it $v$.
  \item If $D_v=1$ and $v$ is a gate, wire its output position to the use. If $D_v=1$ and $v$ is an input, the use itself is the exterior bit named $v$.
  \item If $D_v=0$, add a unary all-ones vertex. If $v$ is a gate, wire it to the output position of $v$; if $v$ is a data bit, its position is the exterior bit named $v$.
  \end{itemize}
\item \emph{Witnesses.} Close each witness exterior bit with a unary all-ones vertex.
\end{itemize}
The network is trivalent, its exterior bits are exactly $z$, and every wire joins two different vertices.

\emph{Value.} Fix $z$, and fix the witness bits $u'$ of $C'$ on the wires of the witness closures. Each equality path forces all wires of node $v$ to carry one common bit, equal to $z_v$ or $u'_v$ for an input. In topological order each gate table forces that bit to be the gate's value on $(z,u')$. Hence at most one setting of the remaining wires has a nonzero product. It exists exactly when $C'(z,u')=1$, because of the pin, and then the product is $2^r$. Summing over $u'$ gives the value $2^r\#C'(z)=\#C(z)$ in $k$.

\emph{Volume.} Let $\mathrm{aux}(v)$ be the number of vertices added for node $v$: one if $D_v=0$, none if $D_v=1$, and $D_v-1$ if $D_v\ge2$. Every used witness bit has $D_v\ge1$, so
\[
\sum_v\mathrm{aux}(v)\le\bigl|\{v\text{ data bit or gate}:D_v=0\}\bigr|+\sum_vD_v\le(m+s)+(2s+1).
\]
Adding the $s$ gate vertices, the pin and at most $2s+1$ witness closures gives at most $6s+m+3$ vertices. By trivalency the volume is at most $4(6s+m+3)$.

\emph{The two cases.} If $C$ counts modulo $p=\operatorname{char}k$, then $\#C(z)\cdot1_k=f(z)$. If $C$ is unambiguous, $\#C(z)=f(z)$ already in $\Z$.
\end{proof}

\section{The reduction}\label{sec:reduction}

Words of $b$ bits are read as binary numbers, most significant bit first, and $<$ is the order of $\{0,\dots,2^b-1\}$. For lists $A,Y\in(\{0,1\}^b)^N$ define
\[
\Inc(Y)=\ind{y_1<y_2<\dots<y_N},\qquad \Cov(A,Y)=\ind{y_v\in\set(A)\ \text{for all } v}.
\]
For a list $A$ let $A^0=((a_i,0))_i\in(\{0,1\}^{b+1})^N$, appending a zero bit to each word. For a list $Y$ and $s\in\{0,1\}^N$ let $Y^s=((y_v,s_v))_v$. Set $\varepsilon(1)=1$ and $\varepsilon(0)=-1$. All identities in this section hold in $\Z$.

\begin{lemma}[Sorting certificate; {\cite[\S4]{cruz10}}]\label{lem:cert}
For every list $A\in(\{0,1\}^b)^N$,
\[
\ED_{N,b}(A)=\sum_{Y\in(\{0,1\}^b)^N}\Inc(Y)\,\MSE_{N,b}(A,Y)=\sum_{Y\in(\{0,1\}^b)^N}\Inc(Y)\,\Cov(A,Y).
\]
\end{lemma}

\begin{proof}
Suppose $\Inc(Y)=1$, so $Y$ has $N$ distinct entries.
\begin{itemize}
\item If $\MSE(A,Y)=1$, every $y_v$ lies in $\set(A)$, so $\Cov(A,Y)=1$.
\item If $\Cov(A,Y)=1$, then $\set(Y)\subseteq\set(A)$ and $N=|\set(Y)|\le|\set(A)|\le N$. Hence $\set(A)=\set(Y)$ has $N$ elements, so $A$ is distinct and is a rearrangement of $Y$, that is, $\MSE(A,Y)=1$.
\end{itemize}
Both sums therefore count the strictly increasing $Y$ with $\set(Y)=\set(A)$ and $|\set(A)|=N$. If $A$ is distinct, its sorted list is the only one. If $A$ has a repeated word, there is none.
\end{proof}

\begin{lemma}[Reserve words; {after \cite[\S4.1]{oai379g}}]\label{lem:reserve}
For all lists $A,Y\in(\{0,1\}^b)^N$,
\[
\Cov(A,Y)=\sum_{s\in\{0,1\}^N}\ \prod_{v=1}^N\varepsilon(s_v)\cdot\DISJ_{N,b+1}\bigl(A^0,Y^s\bigr).
\]
\end{lemma}

\begin{proof}
The word $(y_v,1)$ differs from every $(a_i,0)$, and $(y_v,0)=(a_i,0)$ exactly when $y_v=a_i$. Hence
\[
\DISJ(A^0,Y^s)=\prod_v\bigl(\ind{s_v=1}+\ind{s_v=0}\,\ind{y_v\notin\set(A)}\bigr).
\]
The sum over $s$ factorizes over $v$:
\[
\sum_s\prod_v\varepsilon(s_v)\,\DISJ(A^0,Y^s)=\prod_v\bigl(1-\ind{y_v\notin\set(A)}\bigr)=\Cov(A,Y).\qedhere
\]
\end{proof}

In \cite[\S4.1]{oai379g} the selector at address $j$ chooses between the reserve word $(j,1,0^h,0)$ and a comparison word. That reserve word carries the address because it sits inside a distinctness test, where reserve words must differ from each other. Disjointness ignores repetitions within one list, so here $(y_v,1)$ serves as the reserve word.

\begin{lemma}[Batch encoding]\label{lem:batch}
Let $w\ge1$ and $\tau\ge0$, and put $t=2^\tau$, $M=2^{w+\tau}$ and $\beta=2w+\tau$. For lists $x^{(1)},\dots,x^{(t)}$ of $2^w$ words of $2w$ bits, let $Z(x)$ be the list of the $M$ words $(\langle\ell\rangle,x^{(\ell)}_i)$, for $1\le\ell\le t$ and $1\le i\le2^w$, where $\langle\ell\rangle$ is the $\tau$-bit binary form of $\ell-1$. Then
\[
D_w^{\otimes t}(x)=\ED_{M,\beta}\bigl(Z(x)\bigr).
\]
\end{lemma}

\begin{proof}
Words from different lists differ in their first $\tau$ bits. Two words from the same list coincide exactly when their last $2w$ bits do.
\end{proof}

\begin{lemma}[Comparator chain]\label{lem:inc}
For $M\ge2$, $\Inc$ on $M$ words of $\beta$ bits has a deterministic circuit with at most $6M\beta$ gates.
\end{lemma}

\begin{proof}
For $y<y'$, scan from the most significant bit and keep two flags: whether the prefixes read so far are equal, and whether the prefix of $y$ is smaller. Each bit updates them with at most five gates:
\begin{itemize}
\item $\neg y_j\wedge y'_j$;
\item its conjunction with the equality flag;
\item the disjunction of that with the smaller flag;
\item $\ind{y_j=y'_j}$;
\item the conjunction of that with the equality flag.
\end{itemize}
At the most significant bit the two flags are just $\neg y_1\wedge y'_1$ and $\ind{y_1=y'_1}$, two gates, so no constant gates are needed. The $M-1$ comparisons and the conjunction of their results take at most $5\beta(M-1)+M-2\le6M\beta$ gates.
\end{proof}

\begin{proposition}[Reduction]\label{prop:reduction}
Let $k$ be a field, $w\ge1$ and $\tau\ge0$, with $t,M,\beta$ as in Lemma~\ref{lem:batch}. Then
\[
\vol_k\bigl(D_w^{\otimes t}\bigr)\le\vol_k\bigl(\DISJ_{M,\beta+1}\bigr)+162M\beta,\qquad
\vol_k\bigl(D_w^{\otimes t}\bigr)\le\vol_k\bigl(\MSE_{M,\beta}\bigr)+162M\beta.
\]
\end{proposition}

\begin{proof}
Let $N_I$ be the network that Lemma~\ref{lem:sim} gives for the circuit of Lemma~\ref{lem:inc}. Its exterior bits are the $M\beta$ bits of a list $Y$, and its volume is at most $24\cdot6M\beta+4M\beta+12=148M\beta+12$.

\emph{Disjointness.} Let $N_D$ be a trivalent network over $k$ for $\DISJ_{M,\beta+1}$ of volume $\vol_k(\DISJ_{M,\beta+1})$, with exterior bits the words $a_1,\dots,a_M$ and $b_1,\dots,b_M$ of $\beta+1$ bits. Index the $a$-words by the pairs $(\ell,i)$ in the order of Lemma~\ref{lem:batch}. Apply Lemma~\ref{lem:ops} as follows.
\begin{itemize}
\item[(i)] Pair the first $\beta$ bits of each $b_v$ with the bits of $y_v$ in $N_I$. This removes $M\beta$ wires.
\item[(ii)] Close the last bit of each $b_v$ with the unary table $\varepsilon$, adding $M$ vertices.
\item[(iii)] Close the first $\tau$ bits of $a_{(\ell,i)}$ with the pins $\ind{\,\cdot=\langle\ell\rangle_j}$, and its last bit with the pin $\ind{\,\cdot=0}$. This adds $M(\tau+1)$ vertices.
\end{itemize}
The remaining exterior bits are the middle $2w$ bits of each $a_{(\ell,i)}$; call them $x^{(\ell)}_i$. There are $tn_w$ of them. By Lemma~\ref{lem:ops} and Lemmas~\ref{lem:reserve}, \ref{lem:cert} and~\ref{lem:batch}, the network represents
\begin{align*}
x\mapsto\sum_{Y,s}\Inc(Y)\prod_v\varepsilon(s_v)\,\DISJ\bigl(Z(x)^0,Y^s\bigr)
&=\sum_Y\Inc(Y)\,\Cov\bigl(Z(x),Y\bigr)\\
&=\ED\bigl(Z(x)\bigr)=D_w^{\otimes t}(x).
\end{align*}
These are identities in $\Z$, so they hold in $k$. Using $\tau\le\beta$ and $M\beta\ge1$, the volume is at most
\[
\vol_k(\DISJ_{M,\beta+1})+148M\beta+12-M\beta+M(\tau+2)\le\vol_k(\DISJ_{M,\beta+1})+162M\beta.
\]

\emph{Multiset equality.} Do the same with a network for $\MSE_{M,\beta}$. Pair all $\beta$ bits of each $b_v$ with $y_v$, attach no selector weights, and pin only the first $\tau$ bits of each $a_{(\ell,i)}$. Lemmas~\ref{lem:cert} and~\ref{lem:batch} give the value $D_w^{\otimes t}(x)$ directly. The volume is at most
\[
\vol_k(\MSE_{M,\beta})+148M\beta+12-M\beta+M\tau\le\vol_k(\MSE_{M,\beta})+160M\beta.\qedhere
\]
\end{proof}

\begin{theorem}\label{thm:volume}
Let $k$ be a finite field and $\sigma=\sigma(k)\le1$ as in Input~\ref{inp:volume}. There is $w_1=w_1(k)$ such that the following holds for all $w\ge w_1$ and $0\le\tau\le w$, with $M=2^{w+\tau}$ and $\beta=2w+\tau$:
\[
\vol_k(\DISJ_{M,\beta+1})>Mw^{1+\sigma}\qquad\text{and}\qquad\vol_k(\MSE_{M,\beta})>Mw^{1+\sigma}.
\]
\end{theorem}

\begin{proof}
Since $t=2^\tau\le2^w$, Input~\ref{inp:volume} gives $\vol_k(D_w^{\otimes t})>tn_ww^\sigma=2Mw^{1+\sigma}$ for large $w$. By Proposition~\ref{prop:reduction} and $\beta\le3w$,
\[
\vol_k(\DISJ_{M,\beta+1})>2Mw^{1+\sigma}-486Mw\ge Mw^{1+\sigma}
\]
once $w^\sigma\ge486$. The same holds for $\MSE_{M,\beta}$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{lemma}[Padding]\label{lem:pad}
Let $M\le N$ and $b'\le b$. Suppose a circuit of size $s$ computes $\DISJ_{N,b}$ (or $\MSE_{N,b}$) by counting modulo $p$, unambiguously, or deterministically. Then a circuit of size at most $s+1$ computes $\DISJ_{M,b'}$ (or $\MSE_{M,b'}$) in the same way.
\end{lemma}

\begin{proof}
Let $A',B'$ be lists of $M$ words of $b'$ bits. Prefix every word with $b-b'$ zeros, which is injective.
\begin{itemize}
\item For $\DISJ$, append $N-M$ copies of the first word of $A'$ to $A'$, and $N-M$ copies of the first word of $B'$ to $B'$. This changes neither $\set(A')$ nor $\set(B')$.
\item For $\MSE$, append $N-M$ copies of the all-zero word to both lists. This preserves whether the multisets are equal.
\end{itemize}
Every data bit of the original circuit thereby becomes a data bit of the new instance or the constant $0$. Feed every constant position from one new constant gate, and keep the witness bits. Then $\#C$ is preserved pointwise.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $N\ge4$, $b\ge\tfrac32\log_2N+2$, and let $L=\lfloor\log_2N\rfloor$. Put
\[
w=\min\{L,\ b-1-L\},\qquad \tau=L-w,\qquad M=2^L,\qquad \beta=2w+\tau=L+w.
\]
These satisfy the hypotheses of Theorem~\ref{thm:volume} and Lemma~\ref{lem:pad}:
\begin{itemize}
\item $b-1-L\ge\tfrac12L+1$, so $w\ge L/2$ and $0\le\tau\le w$;
\item $M\le N$;
\item $\beta+1=L+w+1\le b$.
\end{itemize}
Take $N_0$ so large that $N\ge N_0$ forces $L/2\ge w_1(k)$ and $(L/2)^\sigma\ge312$, so that $w^\sigma\ge312$.

Let a circuit of size $s$ compute $\DISJ_{N,b}$ by counting modulo $p$. By Lemma~\ref{lem:pad}, $\DISJ_{M,\beta+1}$ has such a circuit with at most $s+1$ gates. Lemma~\ref{lem:sim} then gives
\[
\vol_k(\DISJ_{M,\beta+1})\le24(s+1)+8M(\beta+1)+12\le24s+52M\beta\le24s+156Mw.
\]
With Theorem~\ref{thm:volume} this gives $24s>Mw(w^\sigma-156)\ge\tfrac12Mw^{1+\sigma}$. Now use $M>N/2$, $w\ge L/2\ge\tfrac14\log_2N$ (as $N\ge4$) and $\sigma\le1$:
\[
s>\frac{Mw^{1+\sigma}}{48}\ge\frac{N(\log_2N)^{1+\sigma}}{96\cdot4^{1+\sigma}}\ge\frac{N(\log_2N)^{1+\sigma}}{1536}.
\]
For $\MSE_{N,b}$ the same argument with $\MSE_{M,\beta}$ (note $\beta\le b$) gives the same bound. This proves (a) with $c_0=1/1536$.

For (b), $n=2Nb\le2CN\log_2N$. Moreover $\log_2n\le2\log_2N$ once $N\ge2C\log_2N$, which holds for $N\ge N_1(C)$. Since $\sigma\le1$,
\[
N(\log_2N)^{1+\sigma}\ge\frac{n}{2C}\Bigl(\frac{\log_2n}{2}\Bigr)^{\sigma}\ge\frac{n(\log_2n)^\sigma}{4C}.
\]

For the last sentence of the theorem, note first that every fan-in-two Boolean circuit is deterministic, hence unambiguous. For an unambiguous circuit, Lemma~\ref{lem:pad} gives an unambiguous circuit for the padded instance, and the second case of Lemma~\ref{lem:sim} gives the same volume bound over every field. So the argument above applies verbatim over any finite field $k$. Now let $b=2\lceil\log_2N\rceil+d$ with $d$ fixed. Then $b\ge2\log_2N+d\ge\tfrac32\log_2N+2$ and $b\le2\log_2N+2+d\le3\log_2N$ for all large $N$.
\end{proof}

\section{Remarks}\label{sec:remarks}

\paragraph{The exponent.} The reduction loses only constant factors, so the exponent is $\sigma(k)$ of Input~\ref{inp:volume}. It is no more explicit than there: $\sigma(\F_2)>0$ exists, but its value depends on which branch of \cite[\S4]{oai379g} holds for $\F_2$. Boolean and unambiguous circuits may use any finite field, so if some finite field has no ports, they get every exponent $\sigma<1/2$. The question for $\F_2$ matters only for circuits that count modulo $2$. An improvement of Input~\ref{inp:volume}, for example to $\Omega(tn_w\log n_w)$, would transfer to $\DISJ$ and $\MSE$ in the same way. For both problems that would match the sorting upper bound up to a constant factor.

\paragraph{The other convention for counting.} Some authors accept when $\#C(z)\not\equiv0\pmod p$. By Fermat's little theorem $\#C(z)^{p-1}\equiv f(z)\pmod p$. The conjunction of $p-1$ copies of $C$ with disjoint witness bits has $\#C(z)^{p-1}$ accepting witnesses and $(p-1)s+p-2$ gates. So Theorem~\ref{thm:main} holds in that model too, with $c_0$ divided by $2p$, for $N$ large.

\paragraph{Tagged permutations.} In \cite[\S4.1]{oai379g} the tagged-permutation tensor $\mathrm{Tag}(h,h)$ of \cite[Definition~8.1]{oai379b} takes records $(j_i,x_i)$ and payloads $y_v$. Its value is one when $i\mapsto j_i$ is a permutation and $x_i=y_{j_i}$ for all $i$. It is the specialization
\[
\mathrm{Tag}(h,h)\bigl((j_i,x_i)_i,(y_v)_v\bigr)=\MSE_{2^h,2h}\bigl(((j_i,x_i))_i,\,((v,y_v))_v\bigr),
\]
because the right-hand list has distinct words. Cruz's lookups \cite[\S4]{cruz10} and Weis's remark \cite[\S6.4]{weis} check the sorting certificate through such a tagged permutation. Lemma~\ref{lem:cert} goes directly to $\MSE$, without the tags. Lemma~\ref{lem:reserve} then uses a single $\DISJ$ instance, where \cite[\S4.1]{oai379g} uses two distinctness tests to check a tagged permutation.

\paragraph{What is not covered.}
\begin{itemize}
\item Word lengths $b<\tfrac32\log_2N+2$ fall outside the batch range $t\le2^w$ of Input~\ref{inp:volume}.
\item Permutation testing, the other problem in Cruz's question, is not covered: it carries no payload, so neither identity in \eqref{eq:intro} applies to it.
\item Nothing is claimed beyond the factor $(\log n)^\sigma$.
\end{itemize}

\paragraph{Computational checks.} The identities of Lemmas~\ref{lem:cert}--\ref{lem:batch} were checked over $\Z$. The checks were exhaustive over all inputs of small sizes: Lemma~\ref{lem:cert} up to five words of three bits, and Lemma~\ref{lem:reserve} over all pairs of lists with $Nb\le6$. They were randomized for batches with $w\le3$. The parameter choice in the proof of Theorem~\ref{thm:main} was checked for all $N<2^{16}$. The network constructions of Lemma~\ref{lem:sim} and Proposition~\ref{prop:reduction} were built and contracted exactly on small instances:
\begin{itemize}
\item deterministic, modulo-$2$, modulo-$3$ and unambiguous circuits, including unused witness bits;
\item the full networks for $D_1$ and $D_1^{\otimes2}$ from naive circuits for $\DISJ_{2,3}$, $\DISJ_{4,4}$, $\MSE_{2,2}$ and $\MSE_{4,3}$.
\end{itemize}
All values agreed, and all volumes were within the stated bounds. These checks support the elementary steps only. They say nothing about Input~\ref{inp:volume}.

\paragraph{Acknowledgment and AI assistance.}
Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, drafted this paper, searched for precedents, and ran the computational checks.

\end{document}